\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The k-th power of a hyperbolic operator with constant coefficients in n variables has no strong lacunas if 2k >= n-1},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ssupp}{sing\,supp}
\DeclareMathOperator{\WF}{WF}
\DeclareMathOperator{\Gr}{Gr}

\title{The \(k\)-th power of a hyperbolic operator with constant coefficients in \(n\) variables has no strong lacunas if \(2k\ge n-1\)}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(P\) be a homogeneous polynomial that is hyperbolic with respect to some vector and depends on all its \(n\) variables, and let \(E_k\) be the fundamental solution of \(P(D)^k\) with support in the propagation cone \(C\). We show that the support of \(E_k\) is the whole cone \(C\) if \(2k\ge n-1\), and that the singular support of \(E_k\) is the whole wave front surface and all lacunas of \(P(D)^k\) are Petrowsky lacunas if \(2k\ge n-2\). The same is true for all hyperbolic operators whose principal part is \(P(D)^k\). Atiyah, Bott and G\aa rding proved these statements in 1973 for all \(k\ge k_0\) with a number \(k_0\) that depends on \(n\) and the degree of \(P\) and is not explicit. Examples that they give show that the condition for the support cannot be weakened for any \(n\ge4\), and the condition for the singular support cannot be weakened for any \(n\ge5\). They reduced these statements to a question about the order of the pole of rational forms on the complement of a hypersurface in projective space. We answer it with the theorem of Deligne and Dimca that the Hodge filtration is contained in the filtration by the order of the pole.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(P\) be a homogeneous polynomial of degree \(m\ge1\) in \(n\) variables and \(N\in\RR^n\) a vector with \(P(N)\ne0\) such that for every \(\xi\in\RR^n\) all zeros of the polynomial \(t\mapsto P(\xi+tN)\) are real. Then \(P\) is \emph{hyperbolic with respect to} \(N\). We suppose that \(P\) is \emph{complete}: there is no linear change of the variables after which \(P\) depends on fewer than \(n\) variables. Let \(\Gamma\) be the connected component of the set of all \(\xi\in\RR^n\) with \(P(\xi)\ne0\) that contains \(N\). It is an open convex cone. The \emph{propagation cone} \(C\) of \(P\) consists of all \(x\in\RR^n\) with \(\langle x,\theta\rangle\ge0\) for all \(\theta\in\Gamma\). It has interior points, because \(P\) is complete. Let \(k\ge1\). A polynomial \(Q\) with the principal part \(P^k\) is \emph{hyperbolic with respect to} \(N\) if \(Q(\xi+tN)\ne0\) for all \(\xi\in\RR^n\) and all \(t\in\CC\) for which \(|\operatorname{Im}t|\) is larger than a fixed number. Then the operator \(Q(D)\), \(D=-i\partial\), has exactly one fundamental solution \(E_Q\) with support in \(C\) \cite[Theorem~4.1]{ABG70}.

For \(\xi\in\RR^n\setminus\{0\}\) let \(P_\xi\) be the localization of \(P\) at \(\xi\), that is the first term in the Taylor expansion of \(P\) at \(\xi\) that is not \(0\). It is also hyperbolic with respect to \(N\). Let \(C_\xi\) be its propagation cone. The union \(W\) of all \(C_\xi\) with \(\xi\ne0\) is the \emph{wave front surface}. It is a closed set without interior points that is contained in \(C\) and contains the boundary of \(C\) \cite[Lemma~5.17]{ABG70}. Outside of \(W\) the distribution \(E_Q\) is a real analytic function \cite[Theorem~7.24]{ABG70}. A connected component \(L\) of \(C\setminus W\) is called a \emph{lacuna} of \(Q\) if the function \(E_Q\) can be extended from \(L\) to a smooth function on the closure of \(L\). (In \cite[Section~9]{ABG70} these are called regular lacunas.) It is called a \emph{strong} lacuna if \(E_Q=0\) in \(L\). The inner part of the light cone is a strong lacuna for the wave operator if \(n\ge4\) is even.

For \(x\in C\setminus W\) let \(X\subset\PP^{n-1}\) be the complex hyperplane \(\langle x,\zeta\rangle=0\), and let \(A\subset\PP^{n-1}\) be the hypersurface \(P(\zeta)=0\). Atiyah, Bott and G\aa rding define a class \(\beta(x)\) in \(H_{n-2}(X\setminus A;\CC)\): it is the class of the real points of \(X\), counted in a certain way with orientation, after they have been moved away from \(A\) in an imaginary direction. If \(\beta(x)=0\) for one point \(x\) of a component \(L\) of \(C\setminus W\), then \(L\) is a lacuna of every hyperbolic \(Q\) whose principal part is a power of \(P\) \cite[Theorem~10.3]{ABG70}. For the main part this is due to Petrowsky \cite{Pet45}, and these components are called \emph{Petrowsky lacunas}. In the other direction Atiyah, Bott and G\aa rding proved the following theorem (\cite[Theorems 8.9 and~10.9]{ABG70}, \cite[Lemmas 9.4 and~9.5]{ABG73}). There is a number \(k_0\), which depends only on \(n\) and \(m\), such that for all \(k\ge k_0\) and all hyperbolic \(Q\) with the principal part \(P^k\) the support of \(E_Q\) is \(C\), the singular support of \(E_Q\) is \(W\), and all lacunas are Petrowsky lacunas.

They derive this from a statement on rational forms. Let \(k_0(m,n)\) be the least integer \(k\ge1\) with the following property. For every complete real homogeneous polynomial \(b\) of degree \(m\) in \(n\) variables the rational \((n-1)\)-forms on \(\PP^{n-1}\) with the denominator \(b^k\) and their complex conjugates span the cohomology of degree \(n-1\) of the complement of the hypersurface \(b=0\) \cite[(9.1)]{ABG73}. This number is finite by a theorem on algebraic families \cite[Proposition~5.2]{ABG73}, and it is \(1\) for \(n=3\) and \(m\ge3\) \cite[(9.3)]{ABG73}. For \(n\ge4\) no bound for it was given. We show that it is the least integer \(k\ge(n-1)/2\) for \(m\ge3\) and \(n\ge2\), and so we get the theorem with explicit numbers.

\begin{theorem}\label{thm:main}
Let \(P\) be homogeneous, complete and hyperbolic with respect to \(N\), let \(k\ge1\) be an integer, and let \(Q\) be a polynomial with the principal part \(P^k\) that is hyperbolic with respect to \(N\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(2k\ge n-1\), then \(\supp E_Q=C\).
\item If \(2k\ge n-2\), then \(\ssupp E_Q=W\), and all lacunas of \(Q\) are Petrowsky lacunas. More precisely, the wave front set of \(E_Q\) consists of all \((x,\xi)\) with \(\xi\ne0\) and \(x\in C_\xi\).
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:sharp}
For every \(n\ge4\) there is a complete hyperbolic polynomial \(P\) in \(n\) variables such that \(\supp E_{P^k}\ne C\) for all \(k\ge1\) with \(2k<n-1\). For every \(n\ge5\) there is a complete hyperbolic polynomial \(P\) in \(n\) variables such that \(\ssupp E_{P^k}\ne W\) for all \(k\ge1\) with \(2k<n-2\).
\end{theorem}

The polynomials in Theorem~\ref{thm:sharp} are examples of Atiyah, Bott and G\aa rding \cite[Examples 8.6 and~8.7]{ABG70}. For \(k=1\) Theorem~\ref{thm:main} says that there are no strong lacunas for \(n\le3\) and that all lacunas are Petrowsky lacunas for \(n\le4\). This is \cite[Theorem~7.7 (a), (b)]{ABG73}. Atiyah, Bott and G\aa rding conjectured that the statement on Petrowsky lacunas is true for all \(n\) and \(k\) \cite[Conjecture~10.8]{ABG70}. They proved it if \(A\) has only normal crossings \cite[Theorem~7.7 (c)]{ABG73}. For \(2k<n-2\) and arbitrary \(P\) the conjecture is open as far as we know. For \(k=1\) and operators with at most double characteristics H\"ormander determined the wave front set of the fundamental solution \cite{Hor92}.

Another explicit number follows from papers of Uchida and Saito. Uchida proved that \(\supp E_P=C\) if \(-1\) is the only integer that is a zero of the Bernstein--Sato polynomial of \(P\) \cite[Theorem~1.2]{Uch02}. For the powers \(P^k\) his proof shows that all three statements are true if \(k\ge j\), where \(j\) is the largest integer for which \(-j\) is a zero of this polynomial. By a theorem of Saito we have \(j\le n-1\) for \(n\ge2\) \cite[Theorem~0.4]{Sai94}, and \(j=n-1\) if \(A\) is smooth and \(m=n\) \cite[p.~164]{Sai94}. Theorem~\ref{thm:main} replaces \(n-1\) by one half of it. Wei \cite[Theorem~1.1]{Wei26} proved that \(i^{-mk}E_{P^k}\) is positive in the interior of \(C\) for \(k\ge4096n^2\), if \(P(N)>0\).

\emph{The idea of the proof.} In a lacuna \(L\) of \(P^k\) the derivatives of \(E_{P^k}\) of high order vanish. By the formulas of Herglotz, Petrowsky and Leray they are integrals of rational forms over \(\beta(x)\), and these forms have poles of order at most \(k\) on \(A\). If \(\beta(x)\ne0\), then such integrals can vanish only if the forms with poles of order at most \(k\) and their complex conjugates do not span the cohomology of \(X\setminus A\). This argument is that of \cite[Section~9]{ABG73}. So one has to know which order of the pole is sufficient for a hypersurface in \(\PP^M\). Without the complex conjugates the order \(M\) is sufficient if the hypersurface is smooth \cite{Gri69}. Atiyah, Bott and G\aa rding proved the same for all curves in the plane, and they proved that simple poles are sufficient for these curves if one uses the complex conjugates too \cite[Theorems 6.1 and~6.2]{ABG73}. They did not know whether the order \(M\) is sufficient for singular hypersurfaces in higher dimensions, and it seemed unlikely to them \cite[p.~167]{ABG73}. But this is true, by a theorem that Deligne and Dimca proved in 1990 for all hypersurfaces: the Hodge filtration is contained in the filtration by the order of the pole \cite{DeDi90}. With the complex conjugates about one half of the Hodge filtration is sufficient, because the cohomology has no classes of the lowest weight. This gives the number \(M/2\) instead of \(M\).

\medskip
This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new results have not yet been reviewed and understood in full by a human reader.

\section{Rational forms and their complex conjugates}\label{sec:forms}

Let \(M\ge1\), and let \(\omega=\sum_{j=0}^M(-1)^j\zeta_j\,d\zeta_0\wedge\dots\wedge\widehat{d\zeta_j}\wedge\dots\wedge d\zeta_M\) on \(\CC^{M+1}\). If \(f\) and \(g\) are homogeneous polynomials and \(\deg g=k\deg f-M-1\), then \(gf^{-k}\omega\) is a rational form of degree \(M\) on \(\PP^M\), and it is closed outside of the hypersurface \(f=0\).

\begin{proposition}\label{prop:forms}
Let \(f\) be a homogeneous polynomial of degree \(d\ge1\) in \(M+1\) variables, \(A\subset\PP^M\) the hypersurface \(f=0\) and \(U=\PP^M\setminus A\). Let \(k\ge1\) be an integer with \(2k\ge M\). The classes of the forms \(gf^{-k}\omega\) with homogeneous polynomials \(g\) of degree \(dk-M-1\) and their complex conjugates span the space \(H^M(U;\CC)\).
\end{proposition}

For \(M=2\) and \(k=1\) this is \cite[Theorem~6.1]{ABG73}. If \(dk\le M\), then there are no such forms, and the proposition says that \(H^M(U;\CC)=0\). An example is \(d=2\), \(M=2k\) and a smooth quadric.

\begin{proof}
Let \(f_0\) be the product of the different irreducible factors of \(f\). Then \(gf_0^{-k}=g(f/f_0)^kf^{-k}\). So we may assume that \(f=f_0\). Let \(F\) and \(W_\bullet\) be the Hodge filtration and the weight filtration of the mixed Hodge structure on \(H=H^M(U;\CC)\) \cite{Del71}.

(1) \emph{All weights of \(H\) are at least \(M+1\).} By \cite[Corollaires 3.2.15 and~3.2.17]{Del71} the weights are at least \(M\), and \(W_MH\) is the image of \(H^M(\PP^M;\CC)\), because \(\PP^M\) is a smooth compactification of \(U\). The space \(H^M(\PP^M;\CC)\) is \(0\) if \(M\) is odd, and spanned by \(h^{M/2}\) if \(M\) is even, where \(h\) is the class of a hyperplane. In \(U\) we have \(dh=0\), because the line bundle \(\mathcal O(d)\) has the section \(f\) without zeros. Hence \(W_MH=0\).

(2) \emph{If \(s\) is an integer and \(2s\le M+2\), then \(H=F^sH+\overline{F^sH}\).} For \(l\ge M+1\) let \(\Gr_l^WH=\bigoplus_{a+b=l}H^{a,b}\) be the Hodge decomposition. If \(a<s\) and \(b<s\), then \(a+b\le2s-2\le M\). So for every \((a,b)\) with \(a+b=l\) we have \(a\ge s\) or \(b\ge s\), and \(\Gr_l^WH\) is the sum of \(F^s\Gr_l^WH\) and its complex conjugate. The images of \(F^sH\cap W_lH\) and \(\overline{F^sH}\cap W_lH\) in \(\Gr_l^WH\) are these two spaces. So \(W_lH\subseteq F^sH+\overline{F^sH}+W_{l-1}H\) for all \(l\), and by (1) the statement follows by induction on \(l\).

(3) Let \(1\le s\le M\). By the theorem of Deligne and Dimca \cite[Theorem~2]{DeDi90} \(F^sH\) is contained in the image of the hypercohomology \(\mathbb H^M(\PP^M,\mathcal P)\) of the complex \(\mathcal P\) that has the sheaf \(\Omega^p((p-s+1)A)\) in every degree \(p\ge s\) and \(0\) in the degrees \(p<s\). By Bott's vanishing theorem the cohomology of these sheaves in positive degrees is \(0\) (\cite{Bot57}, see \cite[p.~163]{ABG73}). So this image consists of the classes of the global sections of \(\Omega^M((M-s+1)A)\), and these are the forms \(gf^{-(M-s+1)}\omega\).

For \(s=\lfloor M/2\rfloor+1\) we have \(1\le s\le M\), \(2s\le M+2\) and \(M-s+1=\lceil M/2\rceil\le k\). So (2) and (3) give the proposition, because a form with a pole of order at most \(k\) can be written with the denominator \(f^k\).
\end{proof}

\emph{Remark.} For \(d\ge3\) and \(M\ge3\) the condition \(2k\ge M\) cannot be weakened, not even for smooth hypersurfaces. Let \(A\) be smooth and \(2k<M\), and let \(F\) be the Hodge filtration on \(H=H^M(U;\CC)\). Then the forms \(gf^{-k}\omega\) span exactly the space \(F^{M-k+1}H\) \cite[p.~648]{DeDi90}. All Hodge types \((a,b)\) of \(H\) have \(a+b=M+1\), and the part of type \((a,b)\) is isomorphic to the homogeneous part of degree \(bd-M-1\) of the quotient of \(\CC[\zeta_0,\dots,\zeta_M]\) by the derivatives of \(f\) \cite{Gri69}. It is not \(0\) if \(0\le bd-M-1\le(M+1)(d-2)\). This is so for \(a=b\) if \(M\) is odd, and for \(|a-b|=1\) if \(M\) is even. Since \(2k<M\), these \(a\) and \(b\) are at most \(M-k\). So \(F^{M-k+1}H\) and its complex conjugate do not contain classes of these types, and they do not span \(H\). With the proposition it follows that for \(m\ge3\) and \(n\ge2\) the number \(k_0(m,n)\) of \cite[(9.1)]{ABG73} is the least integer \(k\ge(n-1)/2\).

\section{Proof of Theorem \texorpdfstring{\ref{thm:main}}{1.1}}\label{sec:proof}

We follow the proofs of \cite[Lemmas 9.4 and~9.5]{ABG73}; we only add the use of Proposition~\ref{prop:forms}. Let \(x\in C\setminus W\). We write \(\omega\) for the form in Section~\ref{sec:forms} on \(\PP^{n-1}\) and \(\omega_X\) for the corresponding form on the hyperplane \(X\). By \cite[Section~6]{ABG70} there is a class \(\alpha(x)\) in \(H_{n-1}(\PP^{n-1}\setminus A,X\setminus A)\) with the boundary \(\beta(x)\) such that for all multi-indices \(\gamma\)
\begin{align}
D^\gamma E_{P^k}(x)&=c\int_{\alpha(x)}\zeta^\gamma P(\zeta)^{-k}\omega&&\text{if }|\gamma|=mk-n ,\label{e:alpha}\\
D^\gamma E_{P^k}(x)&=c'\int_{\beta(x)}\zeta^\gamma P(\zeta)^{-k}\omega_X&&\text{if }|\gamma|=mk-n+1 ,\label{e:beta}
\end{align}
with numbers \(c\ne0\) and \(c'\ne0\) that depend only on \(n\). These are the formulas of Herglotz, Petrowsky and Leray \cite[Theorem~7.16]{ABG70}; in the second one a residue on \(X\) has been taken as in the proof of \cite[Lemma~9.4]{ABG73}. The classes \(\alpha(x)\) and \(\beta(x)\) are real, that is they come from the homology with real coefficients. So if an integral over one of them is \(0\), then the integral of the complex conjugate form is \(0\) too. By \cite[Lemma~8.2]{ABG73} we have
\begin{equation}\label{e:notzero}
\alpha(x)\ne0\qquad(x\in C\setminus W) .
\end{equation}

\emph{Step 1: lacunas.} Let \(2k\ge n-2\), and let \(L\) be a lacuna of \(Q\). By \cite[Lemma~9.6]{ABG70} \(E_{P^k}\) is a polynomial in \(L\). It is homogeneous of degree \(mk-n\), so that all derivatives of the order \(mk-n+1\) vanish in \(L\). Let \(x\in L\). We show that \(\beta(x)=0\). For \(n\le2\) this is always so. Let \(n\ge3\). The restriction \(f\) of \(P\) to \(X\) is not \(0\). Otherwise \(\langle x,\cdot\rangle\) would be a factor of \(P\), and for a general real point \(\xi\) of \(X\) the cone \(C_\xi\) would contain \(x\) or \(-x\). But \(x\notin W\) and \(-x\notin C\). Every homogeneous polynomial of degree \(mk-n+1\) on \(X\) is a linear combination of the restrictions of the \(\zeta^\gamma\). So by \eqref{e:beta} the integrals over \(\beta(x)\) of all forms \(gf^{-k}\omega_X\) and of their complex conjugates are \(0\). By Proposition~\ref{prop:forms} with \(M=n-2\) these forms span \(H^{n-2}(X\setminus A;\CC)\). Hence \(\beta(x)=0\), and \(L\) is a Petrowsky lacuna.

\emph{Step 2: the support for \(Q=P^k\).} Let \(2k\ge n-1\), and suppose that \(E_{P^k}\) vanishes in a component \(L\) of \(C\setminus W\). For \(n=1\) this is impossible, because then \(P(\zeta)=P(1)\,\zeta^m\) and \(E_{P^k}\) is a multiple of \(x_+^{mk-1}\) or \((-x)_+^{mk-1}\), and not \(0\). Let \(n\ge2\) and \(x\in L\). By Step 1 \(\beta(x)=0\). From the exact sequence
\[
H_{n-1}(\PP^{n-1}\setminus A)\to H_{n-1}(\PP^{n-1}\setminus A,X\setminus A)\to H_{n-2}(X\setminus A)
\]
with real coefficients it follows that \(\alpha(x)\) is the image of a real class \(\alpha'\) in \(H_{n-1}(\PP^{n-1}\setminus A)\). The restrictions of the forms \(\zeta^\gamma P^{-k}\omega\) with \(|\gamma|=mk-n\) to \(X\) are \(0\). So by \eqref{e:alpha} the integrals of these forms and of their complex conjugates over \(\alpha'\) are \(0\). By Proposition~\ref{prop:forms} with \(M=n-1\) they span \(H^{n-1}(\PP^{n-1}\setminus A;\CC)\). (If \(mk<n\), then there are no such forms, and this space is \(0\).) Hence \(\alpha'=0\) and \(\alpha(x)=0\). This contradicts \eqref{e:notzero}.

\emph{Step 3: the support in general.} Let \(2k\ge n-1\), and suppose that \(\supp E_Q\ne C\). Since \(E_Q\) is analytic outside of \(W\) and \(W\) has no interior points, \(E_Q\) vanishes in a component \(L\) of \(C\setminus W\). For \(t>0\) and \(t\to0\) the distributions \(t^{n-mk}E_Q(t\,\cdot)\) converge to \(E_{P^k}\) \cite[Theorem~4.1]{ABG70}. So \(E_{P^k}=0\) in \(L\), in contradiction to Step 2. This proves (a).

\emph{Step 4: the wave front set.} Let \(2k\ge n-2\) and \(\xi\in\RR^n\setminus\{0\}\). Let \(\mu\) be the degree of \(P_\xi\). By \cite[Lemma~3.42 and Theorem~4.10]{ABG70} the limit \(Q_\xi(\eta)=\lim r^{k(\mu-m)}Q(r\xi+\eta)\) for \(r\to\infty\) exists. It is a hyperbolic polynomial with the principal part \(P_\xi^k\), and
\[
r^{k(m-\mu)}e^{-ir\langle x,\xi\rangle}E_Q\to E_{Q_\xi}\qquad(r\to\infty)
\]
in the sense of distributions. If \((x,\xi)\notin\WF(E_Q)\), then the left side converges to \(0\) near \(x\). Hence \((x,\xi)\in\WF(E_Q)\) for all \(x\in\supp E_{Q_\xi}\). After a linear change of the variables \(P_\xi\) is a complete polynomial in \(n'\) variables. We have \(n'\le n-1\), because \(P_\xi(\eta+s\xi)=P_\xi(\eta)\) for all \(s\in\RR\). The polynomial \(Q_\xi\) depends on the same \(n'\) variables \cite[Lemma~3.52]{ABG70}. If \(n'\ge1\), then we can apply (a) to \(Q_\xi\), because \(2k\ge n-2\ge n'-1\), and see that \(\supp E_{Q_\xi}=C_\xi\). For \(n'=0\) this is clear, because \(C_\xi=\{0\}\) and \(E_{Q_\xi}\) is a multiple of the point mass at \(0\). So \(\WF(E_Q)\) contains all \((x,\xi)\) with \(\xi\ne0\) and \(x\in C_\xi\). It contains no other points by \cite[Theorem~12.6.2]{HorII}. This theorem is true even for the analytic wave front set of \(E_Q\), which is therefore the same set. The projection of this set to \(\RR^n\) is \(W\). With Step 1 this proves (b). \qed

In Step 4 the condition \(2k\ge n-2\) is used only to get \(2k\ge n'-1\). So the wave front set of \(E_Q\) consists of all \((x,\xi)\) with \(\xi\ne0\) and \(x\in C_\xi\), and \(\ssupp E_Q=W\), if \(2k\ge n'-1\) for the numbers \(n'\) that belong to the localizations \(P_\xi\) with \(\xi\ne0\). For \(k=1\) this is \cite[Theorem~7.7 (d)]{ABG73}.

\section{Proof of Theorem \texorpdfstring{\ref{thm:sharp}}{1.2}}\label{sec:sharp}

The polynomials are those of \cite[Examples 8.6 and~8.7]{ABG70}. For an even number \(j\ge4\) let \(\ell_j(\zeta)=\zeta_1^2-\zeta_2^2-\dots-\zeta_j^2\), and let \(K_j\) be the light cone \(x_1\ge(x_2^2+\dots+x_j^2)^{1/2}\) in \(\RR^j\). In the interior of \(K_j\) the fundamental solution of \(\ell_j(D)^k\) is a constant multiple of \((x_1^2-x_2^2-\dots-x_j^2)^{k-j/2}\), and the constant is \(0\) if and only if \(2k<j\) (\cite{Rie49}, \cite[(4.21)]{ABG70}). Let \(e_1,\dots,e_n\) be the unit vectors in \(\RR^n\). For \(n\ge j\) let
\[
P(\zeta)=\ell_j(\zeta_1,\dots,\zeta_j)\,\zeta_{j+1}\cdots\zeta_n ,\qquad N=e_1+e_{j+1}+\dots+e_n .
\]
Then \(P\) is complete and hyperbolic with respect to \(N\), and \(C=K_j\times[0,\infty)^{n-j}\). The distribution \(E_{P^k}\) is a constant multiple of the tensor product of \(E_{\ell_j^k}\) and the functions \((x_i)_+^{k-1}\) with \(j<i\le n\). So for \(2k<j\) it vanishes in the product of the interior of \(K_j\) and \(\RR^{n-j}\).

\emph{The support.} Let \(n\ge4\), and let \(j\) be the largest even number with \(j\le n\). If \(2k<n-1\), then \(2k<j\), and so \(\supp E_{P^k}\ne C\).

\emph{The singular support.} Let \(n\ge5\), and let \(j\) be the largest even number with \(j\le n-1\). If \(2k<n-2\), then \(2k<j\). The localization of \(P\) at \(e_n\) is \(\ell_j\,\zeta_{j+1}\cdots\zeta_{n-1}\). So \(W\) contains the cone \(C_{e_n}=K_j\times[0,\infty)^{n-1-j}\times\{0\}\). But \(E_{P^k}\) is \(0\) near all points of this cone whose first \(j\) coordinates are in the interior of \(K_j\). Hence \(\ssupp E_{P^k}\ne W\). \qed

\end{document}